\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdftitle={Spectral transitions and sharp eigenvalue asymptotics for sampled Laplace Gram matrices},pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}\newtheorem{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cR}{\mathcal R}
\newcommand{\tc}{\tau_\circ}
\newcommand{\rr}{\mathfrak r}
\newcommand{\TW}{F_{\mathrm{TW},2}}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\HH}{\mathcal H}
\newcommand{\rh}{\varrho}
\newcommand{\gh}{\mathfrak g}
\newcommand{\hh}{\mathfrak h}
\newcommand{\mi}{M_\infty}
\allowdisplaybreaks
\title{Spectral transitions and sharp eigenvalue asymptotics for sampled Laplace Gram matrices}
\author{Sultan Zhanakhmetov\\[-1pt]\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study individual eigenvalues of Gram matrices of decaying exponentials sampled at a fixed time step. For uniformly spaced rates on $[1,2]$ we determine the critical number of observations at each spectral fraction and prove relative asymptotics below it, with prefactor $2\pi$ for midpoint sampling at an unrounded horizon. In the transition window we obtain a ratio of two Tracy--Widom distribution values with relative error $O(k^{-2/3})$ for arbitrary distinct rates in a positive compact interval and arbitrary positive weights. The proof combines a uniform geometric last-passage estimate with a comparison of the costs of adding one rate to two Gram determinants.
\end{abstract}

\section{How many samples preserve one mode?}
An observation of a sum of $n$ decaying exponentials gives one row of a weighted Vandermonde matrix. Rank alone requires at least $k$ observations to see the $k$th mode. How many observations preserve its gain to small relative error? The continuous-time problem has a threshold and a critical window \cite{L,T}. In discrete time both the spacing and the position of the first observation matter.

Fix $\delta>0$ and $0\le\alpha<1$. For distinct rates $x_i\in[a,b]\subset(0,\infty)$ and $w_i>0$, $0\le i<n$, put
\begin{equation}\label{model}
 r_i=e^{-\delta x_i},\quad z_i=\frac{1-r_i}{1+r_i},\quad
 (M_N)_{ij}=\delta\sqrt{w_iw_j}(r_ir_j)^\alpha
 \sum_{l=0}^{N-1}(r_ir_j)^l .
\end{equation}
The times are $(l+\alpha)\delta$. We write $\mi$ for the infinite sum and order eigenvalues decreasingly from one. For a grid $x_i=\varphi((i+1/2)/n)$ we take $w_i=\varphi'((i+1/2)/n)/n$.

\begin{theorem}[Uniform rates]\label{main}
Let $\varphi(t)=1+t$, $0<q<1$ and $k=nq+O(1)$. Define $\nu_c,S,e_I,\widehat\omega_I,g_n$ by \eqref{threshold}--\eqref{level} below. Then $\nu_c(q)>q$.
\begin{itemize}
\item[$\bullet$] If $N<k$, $\lambda_k(M_N)=0$.
\item[$\bullet$] If $q<\nu<\nu_c(q)$ and $N=\nu n+\beta_n$ is integral with $\beta_n=O(1)$, then
\begin{equation}\label{sharp}
 \lambda_k(M_N)=2\pi\exp\{\widehat\omega_I(g_n)-nS-2e_I(k-nq-1/2)\}(1+o(1)).
\end{equation}
\item[$\bullet$] If $N/n\to\nu>\nu_c(q)$, then $1-\lambda_k(M_N)/\lambda_k(\mi)=O(e^{-cn})$ for some $c>0$.
\end{itemize}
The estimate in \eqref{sharp} is uniform for bounded index and horizon offsets at fixed $q,\nu,\delta,\alpha$. It also holds for analytic grids with $\varphi(0)>0$, $\varphi'>0$ and condition \textup{(RI)} below.
\end{theorem}

For $\alpha=1/2$ and $\beta_n=0$ the source $g_n$ vanishes. Thus a shift of the sampling times can change the leading constant even when the exponential rate stays fixed. The window theorem below uses the finite matrix itself to locate consecutive modes.

\paragraph{Equilibrium data.}
Let $z(x)=\tanh(\delta x/2)$ and let $\gamma_0$ be the image of Lebesgue measure on $[0,1]$ under $z\circ\varphi$. Write
\[
 G(z,v)=\log\frac{z+v}{|z-v|},\qquad E(\sigma)=\iint G\dd\sigma\dd\sigma .
\]
All constrained minimizations here are over $0\le\sigma\le\gamma_0$ of mass $q$. With $\mu_q^0$ minimizing $E$, put
\begin{equation}\label{threshold}
 \nu_c(q)=\int z^{-1}\dd\mu_q^0(z),\qquad
 \rr_u(z)=\sqrt{z^2+u}.
\end{equation}
Since $z<1$, the threshold exceeds $q$. For $q<\nu<\nu_c$ let $\mu$ minimize
\begin{equation}\label{energy}
 E(\sigma)+\cR_\nu(\sigma),\qquad
 \cR_\nu(\sigma)=\frac12\int_0^\infty
 \left[\int\frac{\dd\sigma(z)}{\rr_u(z)}-\frac{\nu}{\sqrt{1+u}}\right]_+^2\dd u .
\end{equation}
Let $U>0$ solve $\mu(1/\rr_U)=\nu/\sqrt{1+U}$, where measures act on functions by integration. Define
\begin{align}
 y=\zeta_U(z)&=z+\rr_U(z),\qquad l_U(z)=\log\frac{\sqrt{1+U}+\rr_U(z)}{1+z},\nonumber\\
 p(y)&=2\nu l_U(z),\qquad g_n(y)=(1-2\alpha)\delta x+2\beta_n l_U(z).\label{source}
\end{align}
Let $\widehat\mu,\gamma$ be the images of $\mu,\gamma_0$ in $y$, $\eta=\gamma-\widehat\mu$, $\psi=\zeta_U\circ z\circ\varphi$ and $V=2G\gamma-p$. We call $\eta$ the hole measure.

\paragraph{Regular interval condition (RI).}
The support $I=[l,r]$ of $\eta$ lies strictly inside $\psi([0,1])$. Its density is $\sqrt{(y-l)(r-y)}$ times a strictly positive analytic function on a neighborhood of $I$. Its density in the original parameter $t$ is strictly below one. For a constant $S$,
\begin{equation}\label{level}
 V-2G\eta=2G\widehat\mu-p=S\ \text{on }I,\qquad V-2G\eta<S\ \text{elsewhere on }\psi([0,1]).
\end{equation}
Write $\widehat\omega_I$ for the probability minimizing $E$ on $I$ and $e_I=E(\widehat\omega_I)$. We verify (RI) for every fixed step on the uniform grid in Section~\ref{reg}.

\paragraph{Window coordinates.}
Let $\Pi_j$ project onto the first $j$ eigenvectors of $\mi$ and put $Z=\operatorname{diag}(z_i)$. Define
\begin{equation}\label{centers}
 t_j^{(\delta)}=\delta\tr(\Pi_j Z^{-1}),\quad
 h_j^3=\tfrac{\delta^3}4\tr\big(\Pi_j(Z^{-3}-Z^{-1})\big),\quad
 s_j=\frac{N\delta-t_j^{(\delta)}}{h_j}.
\end{equation}
\begin{theorem}[Window]\label{window}
In \eqref{model} let $k\to\infty$, $k\le n$, and $|s_k|\le S_0$ for fixed $S_0$. Uniformly over all such integer $N$, distinct rates in $[a,b]$ and positive weights,
\begin{equation}\label{tw}
 \frac{\lambda_k(M_N)}{\lambda_k(\mi)}
 =\frac{\TW(s_k)}{\TW(s_{k-1})}
 \big(1+O_{a,b,\delta,S_0}(k^{-2/3})\big),
\end{equation}
where $\TW$ is the GUE Tracy--Widom distribution \cite{TW}.
\end{theorem}
The window has width of order $k^{1/3}$ observations. The center in sample units includes $j$ because $1/z_i=1+2r_i/(1-r_i)$. The shift between consecutive centers produces a relative correction of order $k^{-1/3}$. Theorems~\ref{main} and \ref{window} leave open the boundary $N-k=O(1)$ for $N\ge k$ and intermediate approaches to the threshold outside bounded windows.

\paragraph{Strategy of the proof.}
The infinite Gramian becomes a Cauchy matrix after a change of variables. At the threshold a principal minor is governed by a geometric last-passage probability. We approximate this probability uniformly before averaging and track one zero of the characteristic determinant. Below the threshold we choose a Cauchy matrix with a different grid and an external field. The local comparison takes place in a space of polynomials with prescribed zeros. We then exchange nodes without exceeding the available rank and transfer the absolute normalization from the comparison matrix to the observed spectrum.

\paragraph{A Hankel formulation.}
Put $A_{mi}=\sqrt{\delta w_i}\,r_i^{m+\alpha}$, $0\le m<N$. Then $M_N=A^*A$ has the same nonzero eigenvalues, with multiplicities, as the Hankel matrix
\[
 (AA^*)_{ml}=\delta\sum_i w_i r_i^{m+l+2\alpha},\qquad
 \text{moment measure } \delta\sum_{i=0}^{n-1} w_i r_i^{2\alpha}\,\delta_{r_i},
\]
where $\delta_{r_i}$ denotes a unit point mass. The two matrices generally have different sizes. For $N\le n$ the Hankel matrix is positive definite by the Vandermonde rank formula. The Zolotarev bounds of Beckermann and Townsend \cite[Corollary 5.4]{BT} then bound its singular values from above. For a fixed measure, Widom and Wilf \cite{WW} obtained a smallest-eigenvalue asymptotic for compactly supported weights in the Szeg\H{o} class. Berg and Szwarc \cite{BS} study the same edge for more general positive measures. Here the measure changes with n. For $q<\nu$ the index satisfies $k/N\to q/\nu\in(0,1)$, and \eqref{sharp} resolves the leading constant for this individual mode below the threshold.

\paragraph{Related work.}
Sampling for Laplace inversion was studied by Bertero, Boccacci and Pike \cite{BBP2}. Here the spectral index grows with the number of rates. The Schur representation of geometric last passage goes back to Johansson \cite{J}, see also Borodin and P\'ech\'e \cite[(8)--(9)]{BP}. Their edge theorem treats a finite set of perturbations in an exponential model. Emrah's empirical saddle and scale \cite[Sections 3.1 and 4.2]{E} specialize to the sums in Section~\ref{airy}. Byun, Jung and Simm \cite[Theorem 2.1]{BJS} give the limiting law for geometric progressions of parameters. The lattice correction is related to the midpoint principle of Ferrari and Frings \cite[Lemma 2.1]{FF}. Byun, Charlier, Moreillon and Simm \cite[Theorem 1.1]{BCMS} obtain the homogeneous lower tail through its constant term. Our estimates concern arbitrary equal parameter lists in the window and the spectrum of a deterministic Gramian. We use the continuous-time root and comparison arguments of \cite{T,P}, identifying the changes required by discrete sampling.

\section{A minor at the edge}\label{airy}
We derive a quantitative estimate that survives averaging over irregular subsets. Summing the geometric series gives
\begin{equation}\label{cauchy}
 (\mi)_{ij}=\frac{D_iD_j}{z_i+z_j},\quad D_i^2=\delta w_i r_i^{2\alpha}(1+z_i)^2/2,\qquad
 M_N=\mi-E_N\mi E_N,\quad E_N=\operatorname{diag}(r_i^N).
\end{equation}
The Vandermonde factorization gives rank $\min(n,N)$. On a quadrature grid $D_i^2=(z\circ\varphi)'((i+1/2)/n)e^{(1-2\alpha)\delta x_i}/n$. This accounts for the first term of \eqref{source}.

For $|P|=m$ put $t_P^{(\delta)}=\delta\sum_P z_i^{-1}$ and $h_P^3=\delta^3\sum_P(z_i^{-3}-z_i^{-1})/4$. Write $A_P$ for a principal submatrix.
\begin{proposition}\label{conditional}
For $s=(N\delta-t_P^{(\delta)})/h_P$ in a fixed compact set,
\[
 \frac{\det M_{N,P}}{\det M_{\infty,P}}=\TW(s)+O(m^{-2/3}),
\]
uniformly in the lists of Theorem~\ref{window} with $m\to\infty$.
\end{proposition}
By Cauchy--Binet the ratio is the probability that the largest part of a partition under Schur weights $s_{\boldsymbol{\pi}}(r_P)^2$ is at most $N-m$. Indeed the selected powers $0\le p_1<\cdots<p_m<N$ give $\boldsymbol{\pi}_j=p_{m+1-j}-(m-j)$, and the Vandermonde factors cancel. Equivalently it is the last-passage probability on a square with independent weights of law $(1-r_ir_j)(r_ir_j)^l$, $l\ge0$ \cite{BP}. The row and column parameters agree, while opposite off-diagonal entries are independent.

\begin{proof}
\emph{Projection.} In the Hardy space of the disc the vectors $(r_i^p)_{p\ge0}$ represent evaluation at $r_i$. Their orthogonal complement is $\mathcal B H^2$, by division at the prescribed zeros, where
\[
 \mathcal B(v)=\prod_{i\in P}\frac{v-r_i}{1-r_iv}=\sum_{l\ge0}b_l v^l.
\]
Orthonormalizing the vectors converts the Gram ratio to the determinant of identity minus the compression of the tail projection to their span. Interchange the two projections using $\det(1-AB)=\det(1-BA)$. The projection onto the span is $1-T_{\mathcal B}T_{\mathcal B}^*$ with $T_{\mathcal B}$ multiplication by $\mathcal B$. Since $|\mathcal B|=1$ on the circle, completing the convolution to all integer shifts gives the ratio $\det(1-HH^*)$, $H_{ij}=b_{N+i+j+1}$ for $i,j\ge0$.

\emph{A uniform cubic expansion.} Set $L=h_P/\delta\asymp m^{1/3}$ and $C_P=t_P^{(\delta)}/\delta$. Near zero the analytic logarithm vanishing at zero satisfies
\[
 \log\mathcal B(e^w)=mw+2\sum_{i\in P}\sum_{p\ge1}r_i^p\sinh(pw)/p
 =C_Pw+L^3w^3/3+O(m|w|^5).
\]
All $r_i$ lie in a fixed compact subinterval of $(0,1)$. On $w=L^{-1}+i\theta$, $|\theta|\le\pi$, the loss in real part from $\theta=0$ is at least $2\sum_i r_i\sinh(L^{-1})(1-\cos\theta)\ge cL^2\theta^2$ by the first term of the series. Thus for $u=(l-C_P)/L$,
\[
 |Lb_l-\Ai(u)|\le C L^{-2}e^{-u}.
\]
To see the error, use $\xi=L\theta$ in Cauchy's integral. The leading exponent is $(1+i\xi)^3/3-u(1+i\xi)$. On $|\xi|\le L^{1/4}$ the error is bounded by $CL^{-2}(1+|\xi|)^5=o(1)$ uniformly there. Integration against the Gaussian gives the bound. Both remaining tails, including that of the Airy integral on the entire vertical line, are exponentially small in $L^{1/2}$ after extracting $e^{-u}$.

\emph{Two midpoint coordinates.} On $L^2(0,\infty)$ put $A(x,y)=\Ai(s+x+y)$ and let $P_L$ project onto constants on cells of length $1/L$. Embed the matrix $H$ using normalized cell indicators. The index $N+i+j+1$ evaluates the kernel at the two cell centers. The last estimate and Taylor's formula for cell averages bound each entry of $H-P_LAP_L$ by $CL^{-3}e^{-(i+j)/L}$. The first two Airy derivatives satisfy the same exponential envelope by the vertical integral. Hence
\[
 \|H-P_LAP_L\|_{\rm HS}=O(L^{-2}),\qquad
 \|(1-P_L)A\|_{\rm HS}=O(L^{-1})
\]
by summation and the cell Poincar\'e inequality. Passing to squares costs $O(L^{-2})$ in trace norm since the Hilbert--Schmidt norms are bounded. Both
$P_LA^2P_L-(P_LAP_L)^2$ and $A^2-AP_LA$ have trace norm $O(L^{-2})$ by factoring across $1-P_L$. The determinants for $P_LA^2P_L$ and $AP_LA$ agree. Trace-norm continuity on bounded sets now gives the claim since $\det(1-A^2)=\TW(s)$.
\end{proof}

\begin{remark}
For $r_i=A_0 e^{-\kappa_0(i-1)/m}$, $1\le i\le m$, put $u=e^{-\kappa_0}$, $0<A_0<1$, $\kappa_0>0$. Euler--Maclaurin gives $C_P-m=m\omega+b_0+O(m^{-1})$, $L^3=m\sigma^3+O(1)$, where
\[
 \omega=\frac{2}{\kappa_0}\log\frac{1-A_0u}{1-A_0},\quad
 b_0=\frac{A_0}{1-A_0}-\frac{A_0u}{1-A_0u},\quad
 \sigma^3=\frac{1}{\kappa_0}\left(\frac{A_0}{(1-A_0)^2}-\frac{A_0u}{(1-A_0u)^2}\right).
\]
These are the limiting location and scale in the square case of \cite[Theorem 2.1]{BJS}. At $N-m=\lfloor v\rfloor$, $v=m\omega+\sigma m^{1/3}s$, the probability is
$\TW(s)-(b_0+\{v\})\TW'(s)/(\sigma m^{1/3})+O(m^{-2/3})$ for bounded $s$. Midpoint parameters remove $b_0$ but leave the rounding term.
\end{remark}

\section{Extracting one eigenvalue}\label{root}
The first-order term at the projector center depends on the motion of a single characteristic root. We give the argument of \cite[Section 2]{T} with the discrete tilt and keep the sample count integral throughout.

\paragraph{A uniform gap.}
For any positive Cauchy matrix $C_{ij}=d_id_j/(y_i+y_j)$ with distinct nodes in $[a_0,b_0]\subset(0,\infty)$ put $Y_0=\operatorname{diag}(y_i)$, $c=\sqrt{a_0b_0}$ and ${\Theta}=(Y_0-cI)(Y_0+cI)^{-1}$. The displacement equation $Y_0 C+CY_0=dd^*$ gives
\[
 C-{\Theta}C{\Theta}=2c(Y_0+cI)^{-1}dd^*(Y_0+cI)^{-1}.
\]
Interlacing and the singular value bound for ${\Theta}C^{1/2}$ give
\begin{equation}\label{gap}
 \lambda_{i+1}(C)\le\lambda_i({\Theta}C{\Theta})\le\rho\lambda_i(C),\qquad
 \rho=\left(\frac{\sqrt{b_0}-\sqrt{a_0}}{\sqrt{b_0}+\sqrt{a_0}}\right)^2<1 .
\end{equation}

\paragraph{Averaging.}
Write $Z_m(A)=\sum_{|P|=m}\det A_P$, $Z_0=1$, and $\PP_{A,m}(P)=\det A_P/Z_m(A)$ when the denominator is positive. Here $C=\mi$, $A_\delta=\delta Z^{-1}$ and we suppress the superscript $(\delta)$ on the centers. Under $\PP_{C,m}$ we use
\begin{equation}\label{mom}
 \E|t_P-t_m|^2+\E|h_P^3-h_m^3|^2=O(1).
\end{equation}
This is \cite[(13)]{L} applied to the nodes $z_i$ with amplitudes $D_i$. The two statistics are fixed linear combinations of sums of $z_i^{-1}$ and $z_i^{-3}$, and the nodes stay in a positive compact interval.

Set $h=h_k$, $s=s_k$, $\bar t_m=\E t_P$ and $\bar t_0=t_0=0$. We claim that for all $0\le m\le n$,
\begin{equation}\label{av}
 \frac{Z_m(M_N)}{Z_m(C)}=\TW(s)-\frac{\TW'(s)}h(\bar t_m-t_k)
 +O((1+|m-k|)^2/h^2).
\end{equation}
For $|m-k|\le h$, $h_P\asymp h$ and $|t_m-t_k|+|h_m^3-h^3|\le C_1|m-k|$ by the nested projectors. Restrict to $|t_P-t_m|\le h$. The argument of Proposition~\ref{conditional} stays bounded, and replacing $h_P$ by $h$ costs $O((1+|m-k|)/k)$ in mean by \eqref{mom}. Taylor expansion about $s$ gives the stated error. The exceptional probability is $O(h^{-2})$ and its omitted linear term is controlled by Cauchy--Schwarz and \eqref{mom}. Outside this range the quadratic error dominates the constant and linear terms, and the ratio belongs to $[0,1]$.

\begin{proof}[Proof of Theorem~\ref{window}]
Let $\lambda=\lambda_k(C)$, $\Delta_k(w)=w^k\prod_{i\le k}(\lambda_i(C)/\lambda)$ and
\[
 P(w)=\det(I+wC/\lambda)/\Delta_k(w)=\sum p_m w^{m-k},\qquad
 Q(w)=\det(I+wM_N/\lambda)/\Delta_k(w).
\]
By \eqref{gap}, the factorization
\[
 P(w)=(1+1/w)\prod_{i<k}(1+\lambda/(w\lambda_i(C)))
 \prod_{i>k}(1+w\lambda_i(C)/\lambda)
\]
bounds $P$ on fixed compact annuli. Evaluating at half the inner and twice the outer radius absorbs $(1+|m-k|)^2$ in the absolute coefficient sum since $p_m\ge0$. Thus \eqref{av} gives
\[
 Q=\TW(s)P-\TW'(s)B/h+O(h^{-2}),\qquad
 B(w)=\sum p_m(\bar t_m-t_k)w^{m-k}.
\]
The same bounds control $B$ and, on smaller annuli, derivatives. Replacing $C$ in the numerator by $e^{uA_\delta/2}Ce^{uA_\delta/2}$ multiplies each minor by $e^{ut_P}$. At $u=0$ the derivative is $B+t_kP$. For a unit eigenvector $v_k$ the root starting at $-1$ has derivative $v_k^*A_\delta v_k$, by differentiation of the simple eigenvalue. Hence
\[
 B(-1)=-(t_k-t_{k-1})P'(-1),\,
 t_k-t_{k-1}=\delta+2v_k^*\Phi_\delta(X)v_k,\,
 \Phi_\delta(x)=\frac{\delta}{e^{\delta x}-1},\quad X=\mathrm{diag}(x_i).
\]
Choose $\rho<r<1<R<1/\rho$. On this annulus $|P/(1+1/w)|$ is bounded below by $\prod_{j\ge1}(1-\rho^j/r)(1-R\rho^j)>0$. Since $\TW(s)$ is bounded away from zero, Rouch\'e's theorem on the two circles gives $k-1$ and $k$ zeros of $w^kQ$ inside them. Here $N>k$ eventually since $t_k/\delta\ge k/\max z_i$. The intermediate zero $w_*=-\lambda/\lambda_k(M_N)$ satisfies $w_*+1=O(1/h)$. Expanding at $-1$ yields
\[
 \log\frac{\lambda_k(M_N)}{\lambda_k(C)}
 =-\frac{t_k-t_{k-1}}{h}(\log\TW)'(s)+O(h^{-2}).
\]
Since $h_{k-1}/h=1+O(1/k)$ this is \eqref{tw}. Empty products cause no change at $k=n$.
\end{proof}

\section{Freezing the external field}\label{freeze}
We now fix a spectral fraction and describe the comparison matrix. Its parameter is chosen so that varying the parameter has no first-order effect on the energy at the optimizer.

For mass near $q<\nu$ the positive part in \eqref{energy} vanishes beyond a common compact interval. Indeed $\sqrt{1+u}/\rr_u(z)$ decreases uniformly to 1. The penalty is continuous and convex. Strict positivity of $G$ on signed measures of bounded density follows from its expansion in log coordinates as $2\sum_{j\ge1,\ j\ {\rm odd}}e^{-j|\log z-\log v|}/j$, each kernel having strictly positive Fourier transform. The expansion is integrable against the total variation product. Compactness and strict convexity give unique minimizers. If the penalty vanished at $\mu$, its first variation would vanish too, forcing $\mu=\mu_q^0$ contrary to $\nu<\nu_c$. Strict decrease now gives a unique $U>0$.

For $u\ge0$ define $\zeta_u,l_u$ as in \eqref{source} and $\cR_\nu^u$ by integrating the square in \eqref{energy} up to $u$ without the positive part. Direct integration gives
\begin{equation}\label{frozen}
 E(\sigma)+\cR_\nu^u(\sigma)
 =E((\zeta_u)_\#\sigma)-2\nu\sigma(l_u)+\tfrac12\nu^2\log(1+u).
\end{equation}
In fact the pair kernel changes by $\log((\rr_u(z)+\rr_u(v))/(z+v))$, whose derivative is $1/(2\rr_u(z)\rr_u(v))$. At $\mu$ the first variations for $u=U$ and the original penalty agree. By convexity $\widehat\mu$ minimizes $E-\int p$ under the transformed constraint.

Put $y_i(u)=\zeta_u(z_i)$ and define
\begin{equation}\label{K}
 (K_u)_{ij}=
 \frac{D_iD_j\sqrt{\zeta_u'(z_i)\zeta_u'(z_j)}}{y_i(u)+y_j(u)}
 e^{N(l_u(z_i)+l_u(z_j))}.
\end{equation}
Then $K_0=\mi$. For $i\notin P$ write $P+i=P\cup\{i\}$, $z=z_i$ and $\mathcal M_P(u)=\sum_{p\in P}1/\rr_u(z_p)$. The Cauchy determinant and $\zeta_u'=\zeta_u/\rr_u$ give
\begin{equation}\label{cost}
 J_u(z;P)=\frac{\det K_{u,P+i}}{\det K_{u,P}}
 =\frac{D_i^2 e^{2Nl_u(z)}}{2\rr_u(z)}
 \prod_{p\in P}\left(\frac{z-z_p}{\rr_u(z)+\rr_u(z_p)}\right)^2 .
\end{equation}
Here $(\zeta_u(z)-\zeta_u(v))/(\zeta_u(z)+\zeta_u(v))=(z-v)/(\rr_u(z)+\rr_u(v))$. With $D_P(u)=\mathcal M_P(u)-N/\sqrt{1+u}$ differentiation gives
\begin{align}
 \partial_u\log J_u(z;P)&=-1/(2\rr_u(z)^2)-D_P(u)/\rr_u(z),\label{der}\\
 \log\frac{\det K_{u,P}}{\det M_{\infty,P}}
 &=\tfrac12N^2\log(1+u)-\tfrac12\int_0^u D_P(t)^2\dd t.\label{exact}
\end{align}
For the second identity sum the first along a chain of insertions. The first term supplies exactly the diagonal of the square.

\section{The cost of one additional rate}\label{insert}
A principal determinant ratio is the squared norm of an evaluation functional. The discrete cutoff imposes a degree bound. We construct admissible polynomials by matching analytic functions on two circles.

\begin{lemma}\label{ins}
Suppose $N\asymp n$, $N-|P|\ge c n$, $D_P(0)\ge c n$ for fixed $c>0$, and all $z_i$ are distinct in a fixed compact subinterval of $(0,1)$. Let $D_P(u_P)=0$. Uniformly for $i\notin P$,
\begin{equation}\label{I}
 \det M_{N,P+i}/\det M_{N,P}=J_{u_P}(z_i;P)(1+o(1)).
\end{equation}
\end{lemma}

\subsection{The two boundary values}
The hypotheses place $u_P$ in a compact subset of $(0,\infty)$ by monotonicity of $\sqrt{1+u}\,D_P(u)$. The Gram ratio is $\delta w_i r_i^{2\alpha}$ times the squared evaluation norm at $r_i$ on polynomials of degree $<N$ vanishing at the $r_p$, with normalized circle norm. This follows by projecting the evaluation vector off the earlier vectors. Under $v=(1-w)/(1+w)$ and $H(w)=(1+w)^{N-1}p(v)$ the squared norm of $p$ becomes $2\|H\|_N^2$, where
\[
 \|H\|_N^2=\int_\R |H(iy)|^2(1+y^2)^{-N}\frac{\dd y}{2\pi}.
\]
Consequently the ratio is $D_i^2(1+z)^{-2N}$ times the supremum of $|H(z)|^2/\|H\|_N^2$ over the corresponding polynomials with zeros at $z_p$.

Write $u=s^2$, $\eta^2=w^2+s^2$, $\zeta=w+\eta$, $\rr_p=\rr_u(z_p)$ and $\rr_*=\sqrt{1+u}$. On this surface set
\[
 W_\eta=(\rr_*+\eta)^N\prod_{p\in P}\frac{\zeta-\zeta_u(z_p)}{\zeta+\zeta_u(z_p)},\quad
 U_s(\eta)=\frac{W_{-\eta}}{W_\eta}
 =\left(\frac{\rr_*-\eta}{\rr_*+\eta}\right)^N
 \prod_{p\in P}\frac{\rr_p+\eta}{\rr_p-\eta}.
\]
These identities follow from $\zeta(w-\eta)=-s^2$. On the two banks of $w=iy$, $|y|>s$, $\eta=iv$, we have $|W_\eta|^2=(1+y^2)^N$.

The sheet $\re\eta>0$ maps to the disc by $\xi=(\zeta-s)/(\zeta+s)$. In this coordinate
\[
 w=\frac{2s\xi}{1-\xi^2},\quad \eta=s\frac{1+\xi^2}{1-\xi^2},\quad
 \mathfrak j(\xi)=\sqrt{w'(\xi)}=\sqrt{2s}\frac{\sqrt{1+\xi^2}}{1-\xi^2}.
\]
The boundary norm $\|\cdot\|_\partial$ counts both banks of both rays with measure $|dy|/(2\pi)$. Multiplication by $\mathfrak j$ after substitution identifies the corresponding Hardy space with $H^2$ of the disc. At $z>0$ the squared norm of evaluation is
\begin{equation}\label{eval}
 \|K_z\|_\partial^2=\frac1{(1-\xi_z^2)|\mathfrak j(\xi_z)|^2}=\frac1{2\rr_u(z)},\qquad \xi_z=\frac z{s+\rr_u(z)}.
\end{equation}

\paragraph{Upper bound.}
Take $u=u_P$. The function $F=H/W_\eta$ belongs to this space. The zeros remove its possible interior poles, $F=O_n(1/w)$ at infinity compensates the poles of $\mathfrak j$, and $F$ is bounded at the branch points. Its boundary trace is fixed by the unitary involution $\mathcal T f(w,iv)=U_s(iv)f(w,-iv)$. Thus
\[
 |F(z)|^2\le 2\|H\|_N^2\,\|(K_z+\mathcal T K_z)/2\|_\partial^2.
\]
We claim $\langle K_z,\mathcal T K_z\rangle=o(1)$. The phase derivative of $U_s(iv)$ is $2\sum_p\rr_p/(\rr_p^2+v^2)-2N\rr_*/(\rr_*^2+v^2)$. For later use, with $\Delta=N/\rr_*-\mathcal M_P(u)$ and $t\ge0$,
\begin{equation}\label{phase}
 \frac{N\rr_*}{\rr_*^2+t}-\sum_p\frac{\rr_p}{\rr_p^2+t}
 =\frac{\Delta\rr_*^2}{\rr_*^2+t}
 +\sum_p\frac{(\rr_*^2-\rr_p^2)t}{\rr_p(\rr_*^2+t)(\rr_p^2+t)} .
\end{equation}
Here $\Delta=0$. On compact v-intervals away from zero the phase derivative has magnitude at least $c'n$ and the second derivative is $O(n)$. Integration by parts gives $o(1)$ there. The omitted parts are uniformly small by Cauchy--Schwarz since the disc image of the evaluation vector is $1/(\overline{\mathfrak j(\xi_z)}(1-\xi_z\xi))$ and $v=s\cot\theta$ on $\xi=e^{i\theta}$. The factor two therefore cancels the factor one half from symmetrizing. Equations \eqref{eval} and \eqref{cost} give the upper bound.

\subsection{Matching on two circles}
For the lower bound move to $u=u_P+D_0\eps^2$, $\eps=n^{-1/3}$, with $D_0$ a large fixed constant. A vertical line would give $|U_s|\to1$ at infinity. Instead let
\[
 \Omega_{\tc}=\{\eta:\re\eta>\tc(1+|\eta|^2)\},\qquad
 \Gamma_{\tc}=\partial\Omega_{\tc},\quad
 V_m(\eta)=U_s(\eta)\left(\frac{s+\eta}{s-\eta}\right)^m,\quad m=1,2.
\]
Orient the circles counterclockwise. All $s,\rr_p,\rr_*$ are in $\Omega_{2\eps}$ for large n. Uniformly on $\Gamma_{\tc}$, $\eps/2\le\tc\le2\eps$, we have
\begin{equation}\label{damp}
 |V_m(\eta)|\le\tfrac14\exp\{-cn\eps|\eta|^2/(1+|\eta|^2)\}.
\end{equation}
In fact for $t=|\eta|^2$ and positive b in a fixed compact interval,
\[
 \log\left|\frac{b+\eta}{b-\eta}\right|=
 \operatorname{atanh}\frac{2b\tc(1+t)}{b^2+t}
 =\frac{2b\tc(1+t)}{b^2+t}+O(\tc^3).
\]
The extra power in $V_m$ costs $O(\tc)$ in the logarithm. Differentiating $\sqrt{1+u}\,\mathcal M_P(u)$ gives
$-\sum_p(1-z_p^2)/(2\sqrt{1+u}\,\rr_p^3)$, of order $-n$ in this range. Hence $\Delta\asymp D_0n\eps^2$. Multiplying \eqref{phase} by $-2\tc(1+t)$, the first term absorbs $O(n\tc^3+\tc)$ and $\log4$ in magnitude for large $D_0$, while the sum supplies the decay in \eqref{damp}.

Choose $h_m$ in the span of $(s+\eta)^{-j}$, $j\ge1$, with finitely many fixed coefficients. Write $\cC_{\tc}\varpi(\eta)=\oint_{\Gamma_{\tc}}\varpi(t)\dd t/(2\pi i(t-\eta))$. Solve
\begin{equation}\label{match}
 \varpi_m(t)=V_m(t)\big[h_m(-t)+(\cC_\eps\varpi_m)(-t)\big],\qquad t\in\Gamma_\eps .
\end{equation}
The transfer of the exterior Cauchy integral to $-\Gamma_{\tc}$ or to the imaginary axis has norm at most one in $L^2$ of arc length. To verify this, $v=(\eta-1)/(\eta+1)$ maps $\Gamma_\eps,-\Gamma_{\tc},i\R$ to concentric circles of radii $r_\eps,r_{\tc}^{-1},1$ with $r_{\tc}=\sqrt{(1-2\tc)/(1+2\tc)}$. The inverse $g(v)=(1+v)/(1-v)$ gives an isometry by composition and multiplication by $j(v)=\sqrt2/(1-v)$. The identity
\[
 j(v)g'(t)/(g(t)-g(v))=j(t)/(t-v)
\]
carries the integral to the ordinary Cauchy integral. The apparent pole at $v=1$ cancels by exterior decay. The exterior integral on a circle is minus the negative Fourier projection continued outward. A power $v^{-l}$, $l\ge1$, changes norm by $(r_\eps/r')^{l-1/2}$ on radius $r'>r_\eps$. Reflection preserves arc length, proving the claim.

By \eqref{damp} the linear part of \eqref{match} has norm at most $1/4$. On the arc $|t|\le1$, arc length is bounded by a constant times $|d\im t|$ by implicit differentiation. The square of the free term's norm is bounded by
\[
 C\int_\R e^{-cn\eps v^2}\dd v+C\eps^{-1}e^{-cn\eps}=O(\eps),
\]
using the full circumference on the other arc. Thus the Neumann solution has norm $O(\sqrt\eps)$.

\paragraph{Analytic continuation of the density.}
The right side of \eqref{match} defines a holomorphic representative on a neighborhood of the closed annulus between $\Gamma_{2\eps}$ and $\Gamma_{\eps/2}$. For fixed $n$ its reflection is separated from the integration circle, so differentiation under the integral is valid for the original $L^2$ solution. All positive poles of the rational factors lie inside the smaller disc. Replacing the density by this representative leaves its integral unchanged. The transfer estimate to $-\Gamma_{\tc}$ and the same free-term bound give
\begin{equation}\label{annulus}
 \sup_{\eps/2\le\tc\le2\eps}\|\varpi_m\|_{L^2(\Gamma_{\tc})}=O(\sqrt\eps).
\end{equation}
This continues a single solution as the contour changes.

\subsection{A polynomial with the required zeros}
Let $f_m^{\rm in/out}=h_m+\cC_\eps^{\rm in/out}\varpi_m$ and put
\[
 F^{\rm in/out}(w,\eta)=
 \frac{f_1^{\rm in/out}(\eta)}{s+\eta}
 +\frac{w f_2^{\rm in/out}(\eta)}{(s+\eta)^2}.
\]
Use $W_\eta F^{\rm in}(w,\eta)$ in $\Omega_\eps$ and its reflected expression in $-\Omega_\eps$. Outside both discs use
\[
 W_\eta F^{\rm out}(w,\eta)+W_{-\eta} F^{\rm out}(w,-\eta).
\]
To continue the interior branch integrate on the larger circle $\Gamma_{\eps/2}$, and for the exterior branch use $\Gamma_{2\eps}$. In the intervening annulus the difference is the residue $\varpi_m(\eta)$. Equation \eqref{match} therefore gives
\[
 W_\eta(F^{\rm in}-F^{\rm out})(w,\eta)=W_{-\eta}F^{\rm out}(w,-\eta)
\]
on $\Gamma_\eps$ and by continuation in its neighborhood. The projection to $\eta$ is locally invertible there since its critical values are $\pm s$. Reflection handles the second contour.

The possible poles at $\eta=-\rr_p,-s$ lie inside the opposite disc, where only the reflected formula is used. At $w=z_p$ the positive branch gives an exact zero. The sum is invariant under sheet exchange. Near $w=\pm is$ its series in $\eta$ is even, hence analytic in $w$ through $\eta^2=w^2+s^2$. At both points over infinity $|\eta|\to\infty$, and $\zeta$ tends to infinity or zero. The rational product in $W$ stays bounded for fixed n, so $W_{\pm\eta}=O_n(|w|^N)$. Both exterior $f_m$ decay as $1/\eta$ and both $F$ terms are $O_n(|w|^{-2})$. The resulting entire function $H$ is a polynomial of degree at most $N-2$.

\paragraph{Boundary norm.}
Let $F_0$ be the trial function with $f_m$ replaced by $h_m$. On the rays, the replacement of the corrected terms by the trials costs $O(\sqrt\eps)$ in norm by transfer to $i\R$, since $|dy/dv|\le1$ and the two prefactors are bounded. The unmixed terms integrate to $\|F_0\|_\partial^2$. The cross term tends to zero by \eqref{phase} as in the upper bound, now with $\Delta>0$. The amplitudes are bounded near zero and their products are $O((1+|v|)^{-4})$ at infinity. All bounds here concern a fixed trial.

We detail the control on the remaining segment. For a circle of center c and radius a,
\[
 \int_\Gamma\frac{|dt|}{2\pi|t-x|^2}
 =\frac a{\big||x-c|^2-a^2\big|}\le\frac1{\operatorname{dist}(x,\Gamma)}.
\]
For $0\le\eta\le s$ in the interior shift the contour to $\Gamma_{\eps/2}$ and in the exterior to $\Gamma_{2\eps}$. Neither shift crosses the evaluation point. The nearer real endpoint of $\Gamma_{\tc}$ is $\tc+O(\tc^3)$ and the other tends to infinity. Thus the new distance is at least $c'\eps$. By \eqref{annulus} the integral is $O(1)$, including the respective one-sided limits. The reflected term is used on this segment only when $\eta=O(\eps)$ and satisfies the same bound on the original contour.

For $w=iy$, $|y|<s$, $\eta=\sqrt{s^2-y^2}$, we have $|\zeta|=s$ and
\[
 \log\frac{|W_\eta|^2}{(1+y^2)^N}
 =N\log\frac{\rr_*+\eta}{\rr_*-\eta}
 -\sum_p\log\frac{\rr_p+\eta}{\rr_p-\eta}
 \le C_{D_0}\eta/\eps-cn\eta^3.
\]
Indeed the coefficient of $\eta^{2j+1}$ after removal of $2/(2j+1)$ equals
$\Delta\rr_*^{-2j}-\sum_p\rr_p^{-1}(\rr_p^{-2j}-\rr_*^{-2j})$.
The positive terms sum to $O(\Delta\eta)$ since $s/\rr_*<1$ with room to spare. The sum being subtracted is at least $cn$ at $j=1$ and nonnegative otherwise. For $\eta=O(\eps)$ the log is bounded in absolute value by the same series, also controlling the reflected branch. On $[0,s/2]$ use $|dy|\le C\eta\dd\eta$ and put $\eta=\eps t$. The bound is $O(\eps^2)$ since $\int_0^\infty t e^{C_{D_0}t-ct^3}\dd t<\infty$. On $[s/2,s]$ the exponential is uniformly small and $|dy|$ has finite mass. Consequently
\[
 \|H\|_N^2=\|F_0\|_\partial^2+o(1),\qquad
 H(z)/W_{\rr_u(z)}=F_0(z,\rr_u(z))+O(\sqrt\eps)
\]
by the fixed positive distance of the evaluation point from the contour. The error is taken after division, allowing arbitrarily close rates.

\paragraph{Density and return to the original radius.}
Since $w/(s+\eta)=\xi$ and $(s+\eta)^{-1}=(1-\xi^2)/(2s)$, the disc images of all trials are exactly $\mathcal A(\xi)\mathbb C[\xi]$, $\mathcal A(\xi)=(1-\xi^2)\sqrt{1+\xi^2}$. The two terms generate even and odd powers. For a polynomial $p$ approximate $p(\xi)/\mathcal A(t\xi)$ by polynomials at fixed $1/2<t<1$. Then let $t\uparrow1$ using
$|1\pm t^2\xi^2|^2=(1-t^2)^2+t^2|1\pm\xi^2|^2$ on the circle. The ratio $\mathcal A(\xi)/\mathcal A(t\xi)$ is bounded by $t^{-3/2}$ and tends to one almost everywhere. This proves density.

Along any sequence pass to a subsequence where $(s,z)$ converges in a positive compact set. Choose a fixed trial attaining an arbitrarily large fraction of \eqref{eval} at the limiting parameters, then keep its coefficients fixed. The disc images and evaluations depend continuously on the parameters. Taking the subsequence limit before increasing the fraction to one gives the uniform lower bound with $J_u$. Finally \eqref{der} costs $O(\eps^2+n\eps^4)=o(1)$ in the logarithm on returning to $u_P$, since $D_P(u_P)=0$ and $D_P'=O(n)$. This proves Lemma~\ref{ins}.

\section{Normalization of the comparison matrix}
Fix $K=K_U$ and $j=nq+O(1)$. We compute $a_j(K)=Z_j(K)/Z_{j-1}(K)$ with one common $U$ for all these sizes. We follow the complementary-minor calculation of \cite[Section 4]{P}, retaining the source due to sampling. Indeed $D_i^2\zeta_U'(z_i)=\widetilde w_i e^{(1-2\alpha)\delta x_i}$ by \eqref{cauchy}, so the squared amplitude in \eqref{K} is $\widetilde w_i e^{np(y_i)+g_n(y_i)}$.

Write $y_i=\psi(t_i)$, $t_i=(i+1/2)/n$, $\widetilde w_i=\psi'(t_i)/n$, $d=1-q$, $\ell=n-j$, $b_\ell=\ell-nd$, $\theta=\eta/d$, and $W=V/d$. For the complement $P^c$ of $P$, let $\mathcal D(g)$ denote the sum below with an additional source $g$. Direct division by the full determinant gives
\begin{align*}
 Z_j(K)&=\det K\,(4\pi^2)^{-\ell}\mathcal D(-g_n),\\
 \mathcal D(g)&=\sum_{|P^c|=\ell}\prod_{i\in P^c}\frac{v_i}{2y_i}e^{-np(y_i)+g(y_i)}
 \prod_{\substack{i<m\\i,m\in P^c}}\left(\frac{y_i-y_m}{y_i+y_m}\right)^2,\\
 v_i&=\frac{4\pi^2}{\widetilde w_i}\left(2y_i\prod_{m\ne i}\frac{y_i+y_m}{|y_i-y_m|}\right)^2.
\end{align*}
Here and below the products in a subset use the original node ordering. The last pair product corrects double counting when both nodes are missing. By \cite[Lemma 3.1, (3.1)]{C}, on interior compact sets
\[
 v_i e^{-np(y_i)}=\widetilde w_i\exp\{nV(y_i)+J_1(y_i)/n+O(n^{-3})\}.
\]
Here $\psi$ satisfies the grid bounds there by positivity and two-sided derivative bounds. With $\mathfrak D(t,u)=\log((\psi(t)+\psi(u))(t-u)/(\psi(t)-\psi(u)))$ continued at equality,
\[
 12J_1(\psi(t))=1/t+1/(1-t)-\mathfrak D_u(t,1)+\mathfrak D_u(t,0).
\]
This correction comes from midpoint summation of $\mathfrak D$ and Stirling's formula for the two half-shifted gamma factors. Globally the log weight is $nV(y_i)+O(\log n)$ before adding $g$. Both $J_1$ and $V$ are analytic on interior compact intervals, as follows for $V$ by integrating $\mathfrak D(t,u)-\log|t-u|$ in $u$.

\subsection{A common quadrature estimate}
Choose a closed interval $Y$ slightly larger than $I$ and interior to the grid range, so the analytic density factor stays positive on $Y$. Define
\[
 I_\ell[W;H]=\frac1{\ell!}\int_{Y^\ell}
 \prod_i e^{\ell W(y_i)+H(y_i)}\frac{dy_i}{2y_i}
 \prod_{i<m}\left(\frac{y_i-y_m}{y_i+y_m}\right)^2 .
\]
\begin{lemma}\label{quad}
For bounded real sources $g$ on the grid range, holomorphic and uniformly bounded on a common neighborhood of $Y$, and bounded $b_\ell$,
\[
 \log\mathcal D(g)=\log I_\ell[W;-b_\ell W+J_1/n+g]+O(n^{-2}).
\]
\end{lemma}
\begin{proof}
\emph{The equilibrium for mixed coordinates.} The argument adapts \cite[Section 4]{C}. We give the details that allow the field to change. Among all positive measures of mass $d$ on the grid range, $\eta$ uniquely maximizes $\xi(V)-E(\xi)$. Indeed the difference from its value at $\eta$ is
\[
 (\xi-\eta)(V-2G\eta-S)-E(\xi-\eta)\le0
\]
by (RI) and positivity of $G$. No upper density constraint is needed for this inequality.

Here $-np$ has already entered $nV$. Only the residual source is required to be bounded. In particular the equilibrium inequality still holds if the continuous coordinates accumulate above the original density constraint.

\emph{Uniform concentration.} Align the ends of $\psi^{-1}(Y)$ with multiples of $1/n$ by moving them $O(1/n)$, giving an interval $Y_n$ in physical coordinates. Consider the full discrete sum and also labeled integrals on $Y_n$ with ideal field $nV+J_1/n+g$ and base measure $dy/(2y)$. In the latter, any subset of coordinates may instead use midpoint sums in $t$ with the corresponding Jacobian. The empirical measure normalized by $n$ lies outside any fixed weak neighborhood of $\eta$ with probability $O(e^{-cn^2})$, uniformly in the assignment of coordinates. To see uniformity, put $\xi=n^{-1}\sum_i\delta_{y_i}$. For $G_H=\min(G,H)$ the logarithm of the density with respect to the product of the base measures is at most
\[
 n^2\big(\xi(V)-\iint G_H\dd\xi\dd\xi\big)+\ell H+O(n\log n).
\]
The diagonal correction $\ell H$ and the error are independent of the coordinate assignment. On the closed exceptional set the limiting supremum is strictly below the maximum at $\eta$. Otherwise maximizing along a sequence $H\to\infty$, we could extract a weak limit of mass $d$ and test it first against every fixed truncation. Monotone convergence would then give another maximizer. Product volumes cost at most $e^{O(n\log n)}$ for any assignment.

\emph{Lower bound.} Use midpoint quantiles of $\theta$ in $t$. If $m$ is the maximum density of the holes in $t$, their gaps are at least $d/(\ell m)>(1+c_0)/n$ since $m<1$. Round the discrete coordinates and integrate the others within $c_1/n$ of their quantiles for sufficiently small $c_1$. Gaps remain at least $c_2/n$. The normalized contribution of the nearest $\epsilon n$ neighbors is bounded by $C n^{-1}\sum_{i\le\epsilon n}\log(Cn/i)$, which vanishes in successive limits. The rest follows by weak convergence. The same proof works on $Y\cup Y_n$.

\emph{Localization.} For the full discrete law, condition on all but one coordinate. When their measure is sufficiently close to $\eta$, the log weight divided by $n$ outside $Y_n$ is below $S-c$ by truncation and the strict gap. On a fixed subinterval inside $I$ a positive fraction of the nodes are available by $m<1$. At every available node there the exponent is at least $S-\epsilon$ for large $n$ by the same nearest-neighbor bound, since the other nodes are discrete. The exceptional remaining configurations are exponentially rare by the preceding concentration and removal of one atom. A union bound localizes all coordinates with relative loss $O(e^{-c'n})$. Replacing the weights on $Y_n$ now costs $O(n^{-2})$ in the logarithm.

\emph{One coordinate.} Symmetrize with $1/\ell!$, since collisions have zero weight. Holding the other coordinates $y_i$ fixed, the one-variable integrand in $t$ is
\[
 f(t)=\frac{\psi'(t)}{2\psi(t)}e^{(nV+J_1/n+g)(\psi(t))}
 \prod_i\left(\frac{\psi(t)-y_i}{\psi(t)+y_i}\right)^2 .
\]
For good remaining measures the integral is at least $m_f=e^{n(S-\epsilon)}$ by Jensen on an interior subinterval. Averaging the logarithm of each pair over this interval gives a continuous function of the other point, even at collisions. This also supplies the continuous localization bound for replacing $Y_n$ by $Y$ using their union.

On a thin rectangle about the aligned interval $f$ is holomorphic. On the vertical ends $n^{-1}\log|f|\le S-c$ by the strict gap and truncation from below of the log pair factor. On the horizontal sides at height $y$ the limiting upper bound is $S+2\pi m y+O(y^2)$. The real part of the analytic terms changes by $O(y^2)$ and the singular increment is bounded by
$m\int_{\R}\log(1+y^2/v^2)\dd v=2\pi m y$.
Choose $y$ first, then $\epsilon$ smaller than the available margin to $2\pi y$, then the weak neighborhood. At fixed height the kernels are continuous since $\psi$ is univalent in a thin neighborhood by compactness and local invertibility. Thus for some $c'>0$ the bounds are $m_f e^{(2\pi y-c')n}$ on the horizontal sides and $m_f e^{-c'n}$ on the ends. For clarity, the residue multiplier $-\pi\tan(\pi n t)$ has residue $1/n$ at the midpoints. On the horizontal sides $\tan(\pi nt)$ differs from $\pm i$ by at most $2/(e^{2\pi ny}-1)$, and on the aligned ends its modulus is at most one. Applying \cite[Lemma 4.2]{C} gives relative error $O(e^{-c'n})$ for one replacement. Bad remaining configurations have relative mass $O(e^{-c''n^2})$ under each of the two adjacent mixed laws separately. More explicitly, if $A_j$ is the mixed integral with the first $j$ coordinates replaced, and $A_j^+$ restricts the other $\ell-1$ coordinates to the common good set for this step, then
\[
 \frac{A_{j+1}}{A_j}=
 \frac{A_{j+1}}{A_{j+1}^+}\,
 \frac{A_{j+1}^+}{A_j^+}\,
 \frac{A_j^+}{A_j}=1+O(e^{-c'n}).
\]
Here both restrictions refer to the same step. The outer factors differ from one by $O(e^{-c''n^2})$. Thus the accumulated log error is $O(ne^{-c'n})$. The $O(n^{-2})$ error in the lemma comes from summing the node corrections, since $\ell W-b_\ell W=nV$.
\end{proof}

\subsection{The linear and quadratic terms}
The continuous inputs are \cite[Lemmas 8.1, 10.2 and Theorem 10.1]{C}. In that paper the interaction is $2G$ and the reference measure is exactly $dy/(2y)$. Its condition (P) holds with both fields equal to $W$ and both probabilities equal to $\theta$. Indeed $W-2G\theta=S/d$ on $I$ and is strictly smaller everywhere else in $Y$. The two edges are interior and the positive analytic factor extends across $Y$. This also checks the extra strictness in the absolute normalization theorem. With $f_W=\theta(W)-E(\theta)$ those results give, for uniformly bounded analytic sources on a fixed neighborhood,
\begin{align*}
 \log I_\ell[W;0]&=\ell^2 f_W+\ell\log(2\pi)-\tfrac1{12}\log\ell+C_W+O(\ell^{-1}),\\
 \log\frac{I_\ell[W;H]}{I_\ell[W;0]}&=\ell\theta(H)+\tfrac12\cC(H,H)+O(\ell^{-1}),\\
 \cC(g,W)&=\theta(g)-\omega(g)
\end{align*}
with a symmetric bilinear form $\cC$ and the probability $\omega=\widehat\omega_I$. The first expansion uses the matrix integral expansions of \cite[Theorem 1.4]{BG} and \cite[Corollary 7.2]{BGK} through \cite[Section 10]{C}. The diagonal from $dy/(2y)$ cancels the diagonal term in the loop equation, so there is no further linear term in the source.

Integrating the level equality against $\theta$ and $\omega$ gives $\theta(W)=S/d+2E(\theta)$ and $\omega(W)=S/d+2e_I$, using the constant potential of $\omega$ on $I$. Thus
\[
 \ell^2 f_W-b_\ell\ell\theta(W)+\tfrac12 b_\ell^2\cC(W,W)
 =n^2d^2 f_W+nb_\ell S-b_\ell^2e_I .
\]
The linear source terms are $-\ell\theta(g_n)+b_\ell\cC(W,g_n)=-nd\theta(g_n)-b_\ell\omega(g_n)$. The source $J_1/n$ contributes $d\theta(J_1)+O(n^{-1})$. Absorb all terms independent of $j$, including $\cC(g_n,g_n)/2$, into $C_n$. Lemma~\ref{quad} yields
\[
 \log Z_j(K)=C_n+nb_\ell S-b_\ell^2 e_I-b_\ell\omega(g_n)-\ell\log(2\pi)+O(n^{-1}).
\]
Each missing node contributes $-\log(4\pi^2)+\log(2\pi)$. Decreasing $j$ by one increases both $\ell$ and $b_\ell$ by one, with $g_n$ held fixed. Subtraction gives
\begin{equation}\label{aj}
 \log a_j(K)=\log(2\pi)+\omega(g_n)-nS-2e_I(j-nq-1/2)+O(n^{-1}).
\end{equation}

\subsection{Concentration around the chosen radius}
Set $X_P=D_P(U)$ and $f(y)=2y/(y^2+U)=1/\rr_U(z)$. Under $\PP_{K,j}$ the log moment generating functions of the hole sum at $\pm1$ are $\log(\mathcal D(-g_n\pm f)/\mathcal D(-g_n))=\pm n\eta(f)+O(1)$. Jensen's inequality in both directions bounds its mean by $n\eta(f)+O(1)$. Midpoint summation over all nodes and the equation for $U$ give $\E_{K,j} X_P=O(1)$.

\paragraph{Arbitrary tilts.}
Put $Y_0=\operatorname{diag}(y_i)$. The quadrature argument just used only involves two fixed perturbations. For the tail we need all real tilts. With $F=f(Y_0)$ the tilted matrix is $K_t=e^{tF/2}Ke^{tF/2}$, so each principal determinant is multiplied by $e^{t\sum_{i\in P}f(y_i)}$. The node interval and hence the gap bound \eqref{gap} are unchanged.

We still have $Y_0K_t+K_tY_0=vv^\top$. For $c_0=\sqrt{\psi(0)\psi(1)}$, put ${\Theta}=(Y_0-c_0)(Y_0+c_0)^{-1}$. Then
\[
 K_t-{\Theta}K_t{\Theta}=2c_0(Y_0+c_0)^{-1}vv^\top(Y_0+c_0)^{-1}.
\]
Rank-one interlacing and the singular value bound for ${\Theta}K_t^{1/2}$ give $\lambda_{i+1}(K_t)\le\rho_0\lambda_i(K_t)$ with a fixed $\rho_0<1$ bounding $\|{\Theta}\|^2$. In an eigenbasis of $K_t$ the diagonal displacement identity gives $|v_i|^2=2\lambda_i {Y_0}_{ii}$ and hence $|{Y_0}_{il}|\le2\psi(1)\rho_0^{|i-l|/2}$.

Indeed in this basis $(\lambda_i+\lambda_l)(Y_0)_{il}=v_i\overline{v_l}$, so the bound follows by dividing $2\psi(1)\sqrt{\lambda_i\lambda_l}$ by the larger eigenvalue. This step eliminates the size of the diagonal factors, even when the tilt is large.

\paragraph{Conditioning on size.}
The determinantal law with kernel $K_*=K_t(K_t+\lambda_j(K_t)I_n)^{-1}$ conditioned on size $j$ is the tilted law by expansion of $\det(I_n+K_t/\lambda_j(K_t))$. The size $\mathcal N$ is a sum of independent Bernoulli variables with parameters $p_i=\lambda_i/(\lambda_i+\lambda_j)$. Selecting precisely the first $j$ modes gives
\[
 \PP(\mathcal N=j)\ge\tfrac12\prod_{r\ge1}(1+\rho_0^r)^{-2}>0,\qquad
 \sum_i p_i(1-p_i)=O(1).
\]
For the second bound use $1-p_i\le\rho_0^{j-i}$ for $i<j$ and $p_i\le\rho_0^{i-j}$ for $i>j$. The first bound uses the same ratios in the product of success and failure probabilities. The unconditioned variance is $\tr(F^2K_*)-\tr(FK_*FK_*)$, by expanding the one- and two-point determinants. Adding and subtracting $\tr(F^2K_*^2)$ gives
\[
\tr(F^2K_*(I_n-K_*))+\|[F,K_*]\|_{\rm HS}^2/2. \]
The commutator norm is at most $\operatorname{Lip}(f)\|[Y_0,K_*]\|_{\rm HS}$ entrywise in the node basis. In the eigenbasis the latter squared is bounded by a constant times $\sum_{r\ge1}r\rho_0^r$ since $\sum_i(p_i-p_{i+r})^2\le r$ over valid indices. The conditional variance is bounded by the unconditioned variance divided by $\PP(\mathcal N=j)$, using the unconditioned mean as a trial center. In particular, with $\Psi(t)=\log\E_{K,j} e^{tX_P}$, the conditional bound reads $\Psi''(t)\le C$ for every real $t$, with the same $C$. The constant subtracted in $X_P$ has no effect on this derivative. Integrating at any base tilt gives
\[
 \Psi(t+v)-\Psi(t)-v\Psi'(t)\le Cv^2/2\qquad (t,v\in\R).
\]
Chernoff's bound with $v=\pm u/C$ now yields
\begin{equation}\label{tails}
 \PP_{K_t,j}(|X_P-\E_{K_t,j}X_P|>u)\le 2e^{-c_*u^2}.
\end{equation}

\section{Transferring the normalization}
A logarithmic error $o(n^2)$ suffices to locate typical subsets. For an individual eigenvalue we also need an $o(1)$ estimate on a difference between adjacent sizes. We obtain these estimates separately.

\subsection{The macroscopic error}
For $|P|\le nq+O(1)$ put
\[
 H_P=\tfrac12\int_0^\infty [D_P(t)]_+^2\dd t,\qquad
 b(P)=\log\frac{\det M_{N,P}}{\det M_{\infty,P}}+H_P .
\]
The support of the integrand is uniformly bounded since $N-|P|\ge cn$. Fix a small $\lambda_0>0$. If $D_P(0)\ge\lambda_0 n$, then $|P|\ge c_{\lambda_0} n$ and
\[
 -(\sqrt{1+t}\,D_P(t))'=\sum_{p\in P}\frac{1-z_p^2}{2\sqrt{1+t}(z_p^2+t)^{3/2}}\ge c'_{\lambda_0} n
\]
on the common compact interval. Thus for $Q=P+i$ the new root is within $O_{\lambda_0}(1/n)$ of $u_P$ and $D_Q=O(1)$ between them. Expanding the square on the old interval and using \eqref{der} gives
\[
 H_Q-H_P=-\log(J_{u_P}/J_0)+O_{\lambda_0}(1/n),\qquad b(Q)-b(P)=o_{\lambda_0}(1)
\]
by Lemma~\ref{ins}. Here both costs refer to insertion into $P$.

If $D_P(0)\le-\lambda_0 n$, then $H_P=0$. On $|v|=e^h$ the series of Section~\ref{airy} bounds $|\mathcal B(v)|$ by $\exp(h\sum_P z_p^{-1}+Cnh^3)$ for fixed small $h$. Choose $Ch^2<\lambda_0/2$. Cauchy's estimate gives $\sum_{l>N}(l-N)|b_l|^2=O(e^{-c_{\lambda_0} n})$, hence the minor ratio is $1+O(e^{-c_{\lambda_0} n})$ by the trace bound.

Everywhere $|H_Q-H_P|=O(n)$. The finite insertion divided by the infinite one is at most one by inclusion of polynomial spaces in Hardy space. Testing with $\prod_{p\in P}(v-r_p)$ of norm at most $2^{|P|}$ gives the lower bound
\[
 (1-r_i^2)4^{-|P|}\prod_{p\in P}(1-r_ir_p)^2\ge e^{-Cn},
\]
since division by the squared infinite evaluation norm cancels all small differences. Thus each step costs at most $Cn$ in $b$. Along a chain starting at the empty set, $D_P(0)$ increases by a bounded amount at least one per step. Only $O(\lambda_0 n+1)$ steps meet the intermediate strip, including crossings. Dividing by $n^2$ and sending first $n\to\infty$, then $\lambda_0\downarrow0$, gives $\sup_P|b(P)|=o(n^2)$.

\subsection{Typical sets and the upper regime}
Spread mass $1/n$ uniformly over each selected parameter cell and push forward to $z$, obtaining $\sigma_P$. The Cauchy determinant and the preceding bound imply uniformly
\[
 n^{-2}\log\det M_{N,P}=-E(\sigma_P)-\cR_\nu(\sigma_P)+o(1).
\]
The diagonal and adjacent cells cost $O(n^{-1}\log n)$ after normalization. For cells $l\ge2$ positions apart the pair error is $O(1/l)$ before averaging, by the derivative bounds of the grid. The penalty uses uniformly continuous kernels on a fixed compact set and $N/n\to\nu$. The amplitude logarithms cost $O(n\log n)$ before normalization. For $\mi$ the same argument omits the penalty.

For $j=nq+O(1)$ every admissible measure can be approximated weakly by these sets. Round down its cumulative masses multiplied by $n$ at cell boundaries and take successive differences, each zero or one. Adjust $O(1)$ cells for the required size. The energies converge by uniform integrability of the logarithm under the common density bound. Compactness, uniqueness and at most $2^n$ subsets now give probability $O(e^{-cn^2})$ outside any fixed weak neighborhood of the optimizer, under each corresponding law.

This also connects the two notions of center. Under the infinite law with $k/n\to q$, concentration and boundedness give $\E t_P^{(\delta)}/(n\delta)\to\nu_c(q)$. By \eqref{mom}, $t_k^{(\delta)}/(n\delta)$ has the same limit. This alone gives insufficient accuracy to replace the finite centers in \eqref{tw}.

For $\nu>\nu_c$ use only the infinite law. Near $\mu_q^0$ we have $D_P(0)<-cn$, so averaging the trace estimate gives $1-Z_k(M_N)/Z_k(\mi)=O(e^{-c'n})$. The latter ratio is a weighted average of products of individual eigenvalue ratios in $[0,1]$. By \eqref{gap} the weight of the first $k$ indices is bounded below since
\[
 \frac{Z_k(\mi)}{\prod_{i=1}^k\lambda_i(\mi)}
 \le\sum_{0\le d_1\le\cdots\le d_k}\rho^{\sum_i d_i}
 =\prod_{i=1}^k(1-\rho^i)^{-1}\le C_\rho .
\]
Here $d_i$ is the displacement of the $i$th selected index. The deficit of that first product dominates the deficit of its last factor. This proves the upper regime, also for $k/n\to q$ by adjusting $o(n)$ cells.

\subsection{Exchanges below the threshold}
Now $q<\nu<\nu_c$. Let
\[
 d_U(P)=(1+U)^{N^2/2}\frac{\det M_{N,P}}{\det K_P},\qquad
 D_j^*=\E_{K,j}d_U(P).
\]
By \eqref{exact}, $\log d_U(P)=b(P)+\tfrac12\int_0^U D_P^2-H_P$. For $|X_P|\le\eps_0 n$ with $\eps_0$ sufficiently small, the derivative bound on a fixed neighborhood of $[0,U]$ gives $D_P(0)\ge cn$ and $|u_P-U|\le C|X_P|/n$. Hence
\begin{align}
 |\log d_U(P)-b(P)|&\le C|X_P|^3/n,\nonumber\\
 |\log d_U(P+i)-\log d_U(P)|&\le o(1)+C(|X_P|+X_P^2)/n .\label{step}
\end{align}
The first estimate integrates the square between the two radii. The second follows directly from \eqref{I} and integration of \eqref{der}, where $|D_P|=O(|X_P|)$ on that interval.

Any two sets of size $j$ in this region can be connected by pairing their differing elements. Perform exchanges with nonnegative change in $\sum_P1/z_i$ first. At each completed exchange this sum is at least the smaller endpoint sum. Remove before adding, losing at most a constant inside the exchange. Thus $D_P(0)\ge c n/2$ along the path and the sizes are $j-1,j$, even when $2j>N$. The positive-zone estimate for $b$ needs no control on $X_P$ along this path. In at most $2n$ steps this bounds $|b(P)-b_*|\le n\eps_n$ throughout the region for a reference value $b_*$ and $\eps_n\to0$.

By \eqref{tails} at zero tilt and the bounded mean, $D_j^*\ge\tfrac12\exp(b_*-n\eps_n-O(n^{-1/2}))$ on restricting the expectation to $|X_P|\le\sqrt n$. The density of the observed law relative to the comparison law is $d_U/D_j^*$. Choose $\eps_0$ so $C\eps_0<c_*/16$ in \eqref{step}. Summing over unit strips of $|X_P|$ from $\alpha_0\sqrt n$ to $\eps_0n$ for fixed $\alpha_0>0$ bounds their observed probability by
\[
 C e^{2n\eps_n+O(1)}\sum_{r\ge\lfloor\alpha_0\sqrt n\rfloor} e^{-c_*r^2/8}=o(1).
\]
Outside the region use macroscopic concentration and the equation for $U$. Consequently $X_P/\sqrt n\to0$ in probability under both laws.

The polynomial $\det(K^{-1}+\operatorname{diag}(v_i))$ has coefficients proportional to the principal minors and is stable by positivity of the imaginary part for $\im v_i>0$. The covering property \cite[Proposition 2.3]{PP} couples $P\subset Q$ under the comparison laws of sizes $j-1,j$. On $|X_P|\le\alpha_0\sqrt n$, the log ratio of the two densities before normalization is at most $C\alpha_0^2+o(1)$ in absolute value by \eqref{step}. The restricted expectations of $d_U(P),d_U(Q)$ are $D_{j-1}^*(1-o(1)),D_j^*(1-o(1))$ by concentration under the observed laws and $|X_Q-X_P|=O(1)$. Sending $\alpha_0\downarrow0$ proves $D_j^*/D_{j-1}^*\to1$.

\paragraph{Selecting the eigenvalue.}
Thus $a_j(M_N)=a_j(K)(1+o(1))$, since the common factor cancels. By \eqref{aj}, $a_{k+s}(M_N)/a_k(M_N)\to\rho_1^s$ for each fixed integer $s$, where $\rho_1=e^{-2e_I}<1$. Apply \cite[Proposition 9.1(ii)]{C} to the $\min(n,N)$ positive eigenvalues. Both distances from k to the ends of this list diverge. Explicitly, divide $\det(1+wM_N/a_k(M_N))$ by its degree-$k$ term. Newton's inequalities bound both Laurent tails geometrically on compact annuli once sufficiently many fixed ratios have converged. The limit is
\[
 \sum_{s\in\mathbb Z}\rho_1^{s(s+1)/2}w^s
 =\prod_{i\ge1}(1-\rho_1^i)(1+\rho_1^iw)(1+\rho_1^{i-1}/w).
\]
Its windings just inside and outside the unit circle are $-1,0$. The pole at zero has order $k$ before passage to the limit, so the two zero counts are $k-1,k$. The $k$th modulus $a_k(M_N)/\lambda_k(M_N)$ tends to one. This proves \eqref{sharp} under (RI).

\section{Regularity for every fixed sampling step}\label{reg}
For uniform rates on $[1,2]$ the field becomes the potential of a single charge to the left of the grid. Two multiplications remove its pole and turn the density constraint into an affine function. We control the slope introduced by the second multiplication using the equation for $U$.

\subsection{Two derivative identities}
Write $\rh=y^2$, $\rh_i=\zeta_U(z(i))^2$ for $i=1,2$, $c_\pm=\sqrt{1+U}\pm1$ and $a_\pm=c_\pm^2$. Then $a_-\le U<\rh_1<\rh_2<a_+$. We treat the infinite horizon simultaneously by setting $U=0$, $\mu=\mu_q^0$ and omitting the equation for $U$. From $2z=y-U/y$,
\[
 \frac{\sqrt{1+U}+\rr_U(z)}{1+z}=\frac{y+c_-}{y-c_-},\qquad
 1-z^2=\frac{(\rh-a_-)(a_+-\rh)}{4\rh}.
\]
The transformed density with respect to $dy$ satisfies
\[
 d\widehat\mu=f(y^2)\dd y,\qquad
 0\le f(\rh)\le\frac{dx}{dy}=\frac{4(\rh+U)}{\delta(\rh-a_-)(a_+-\rh)} .
\]
In this subsection integrals without limits run from $\rh_1$ to $\rh_2$. For $U>0$ the equation for the radius gives $\int f(t)/(t+U)\dd t=\nu/\sqrt{1+U}$. Since $2\sqrt{1+U}c_-=U+a_-$,
\begin{equation}\label{Lambda}
 0<\Lambda=\int f(t)\dd t-2\nu c_-=\int\frac{t-a_-}{t+U}f(t)\dd t
 \le\frac4\delta\log\frac{a_+-\rh_1}{a_+-\rh_2}.
\end{equation}
For $U=0$ this follows directly. Put
\[
 \Phi(\rh)=(G\widehat\mu)(\sqrt\rh)-\nu G(\sqrt\rh,c_-),\qquad
 \HH v(\rh)=\operatorname{PV}\int\frac{v(t)}{\rh-t}\dd t ,
\]
where $G(y,0)=0$. Distributionally $2\sqrt\rh\,\Phi'=-\HH f+2\nu c_-/(\rh-a_-)$. This follows from $\partial_yG(y,v)=-2v/(y^2-v^2)$, or by isolating $-\log|\rh-t|$ before differentiating. Put
\[
 \hh_1(t)=(t-a_-)f(t),\qquad \hh(t)=(a_+-t)\hh_1(t),\qquad \gh(t)=4(t+U)/\delta .
\]
Then $0\le\hh\le\gh$. Moving each linear factor through the integral gives
\begin{align}
 2\sqrt\rh(\rh-a_-)\Phi'&=-\Lambda-\HH\hh_1,\label{first}\\
 2\sqrt\rh(\rh-a_-)(a_+-\rh)\Phi'&=T-\HH\hh,\quad
 T(\rh)=-(a_+-\rh)\Lambda+\int\hh_1(t)\dd t.\label{second}
\end{align}

\subsection{A strict slope bound}
We claim that throughout the open interval
\begin{equation}\label{slope}
 \frac\delta4\big((\HH\gh)'-\Lambda\big)>2+\tfrac23-\log6>2-\log4>0 .
\end{equation}
For $v=(\rh-\rh_1)/(\rh_2-\rh)$ and $C_0=(\rh_1+U)/(\rh_2-\rh_1)$, direct integration gives
\[
 \frac\delta4(\HH\gh)'=\log v+1+v+C_0(v+2+1/v)>2+2C_0+\log C_0 ,
\]
by minimizing $\log v+C_0/v$. Since $\rh+U=2\rr_U(z)(z+\rr_U(z))$,
\[
 \frac{d\log(\rh+U)}{d\log z}=\frac{z^2}{z^2+U}+\frac{z}{\rr_U(z)}\le2.
\]
With $c=\cosh\delta$, $z(2)/z(1)=(c+1)/c$, so
$C_0\ge c^2/(2c+1)\ge c/3\ge e^\delta/6$ and $C_0\ge1/3$.
The function $\zeta_U(z)^2$ is strictly convex for positive $z$ since $\zeta_U'>0$ and $\zeta_U''\ge0$. Comparing secants to $z=1$ gives
\[
 \frac{a_+-\rh_1}{a_+-\rh_2}\le\frac{1-z(1)}{1-z(2)}
 =\frac{e^{2\delta}+1}{e^\delta+1}<e^\delta .
\]
Thus $\delta\Lambda/4<\delta$ by \eqref{Lambda}, proving \eqref{slope}.

\subsection{Excluding voids and endpoint contact}
Bounded density makes $\Phi$ continuous. Transferring a small amount of mass from particles to unused capacity gives a level $L_0$ with $\Phi\le L_0$ on the particle support and $\Phi\ge L_0$ on the hole support. Otherwise restrictions to two sets of separated potential values could be exchanged to decrease the energy to first order. These nonempty closed supports cover the interval and hence meet, fixing the level.

On any component of $\Phi>L_0$ there are no particles. The right side of \eqref{first} has strictly positive derivative $\int\hh_1(t)/(\rh-t)^2\dd t$, excluding an interior maximum. On a left endpoint component $\Phi'>0$ by the original derivative formula since all particles lie to the right. On a right endpoint component \eqref{first} gives $\Phi'<0$. Thus $\Phi\le L_0$ everywhere.

We need strict inequality at both endpoints. Measure distance $v$ inward from either endpoint and let $s$ be a positive inward increment. The singular part of the difference quotient integrates $s^{-1}\log(v/|v-s|)$ against the bounded density $f(t)/(2\sqrt t)$. For $v>2s$ the integrand is between zero and $2/v$ and tends to $1/v$. For $v\le2s$ substitute $v=sw$. The resulting logarithm is integrable on $[0,2]$, so this part is bounded. If the inverse-distance integral diverges, Fatou's lemma gives infinite lower limit on the far part. Otherwise the rescaled density has mass tending to zero since $1/s\le2/v$ on the near part. Truncating the logarithm and using bounded density then gives zero near contribution. In the finite case the ordinary derivative formulas follow by dominated convergence on the far part and differentiation of the smooth terms. Their inward signs are strictly positive by the original derivative at $\rh_1$ and \eqref{first} at $\rh_2$. Contact at either endpoint would contradict $\Phi\le L_0$.

\subsection{A single band with two soft edges}
A component of $\Phi<L_0$ with both ends interior is saturated. There $\gh-\hh=0$ almost everywhere, so the derivative of $T-\HH\gh+\HH(\gh-\hh)$ is at most $\Lambda-(\HH\gh)'<0$. Equation \eqref{second} excludes an interior minimum. Hence the level set is a closed interior interval $[l_0,r_0]$ of positive length, since it carries the bounded hole density of mass $1-q$.

On its interior $\HH(\gh-\hh)=F=\HH\gh-T$ with $F'>0$. The explicit affine-density transform makes $F$ analytic across the closed band. Finite Hilbert inversion for bounded solutions \cite[Lemma 2.3, (2.1)]{C} gives
\[
 \gh(\rh)-\hh(\rh)=\frac{\sqrt{(\rh-l_0)(r_0-\rh)}}{\pi^2}
 \int_{l_0}^{r_0}\frac{F(t)-F(\rh)}{t-\rh}
 \frac{dt}{\sqrt{(t-l_0)(r_0-t)}} .
\]
The divided difference extends analytically at equality and is strictly positive including the endpoints.

It remains to show that particles persist throughout the band. If $\hh$ vanished identically there, $(\HH\hh_1)'<0$ inside by integration over the exterior, contradicting $\HH\hh_1=-\Lambda$ from \eqref{first}. At any isolated interior zero $\rh_*$, nonnegative analytic $\hh_1$ would vanish at least quadratically. Then
\[
 (\HH\hh_1)'(\rh_*)=-\int_{\rh_1}^{\rh_2}\frac{\hh_1(t)}{(\rh_*-t)^2}\dd t<0,
\]
again impossible. Indeed, write $\hh_1(t)=(t-\rh_*)^2 v(t)$ locally and divide by $\rh-t$. The remaining principal value has factor $(\rh-\rh_*)^2$ and zero derivative there. At the endpoints $\hh=\gh>0$. Thus the hole density in $x$ is $(\gh-\hh)/\gh<1$ with a strict margin. In $y$ it is $(\gh-\hh)/[(\rh-a_-)(a_+-\rh)]$, giving the required analytic factor on $I=[\sqrt{l_0},\sqrt{r_0}]$. Finally $V-2G\eta=2\Phi(y^2)$, giving \eqref{level} with $S=2L_0$. This completes the proof of Theorem~\ref{main}.

\paragraph{Infinite horizon.}
For $U=0$ we have $y=2z$ and $G$ is invariant under common scaling. To check continuity of the endpoints as $q_j\to q$, approximate any admissible measure by scaling down or adding a fraction of unused capacity. Uniform integrability of the logarithm gives convergence of energies and, by uniqueness, weak convergence of minimizers. Truncation gives uniform convergence of potentials, hence convergence of their maxima. Every limit point of hole supports lies at the limiting maximum, and each neighborhood of a point in the limiting band eventually has positive hole mass. This proves endpoint continuity and condition (F) of \cite{C}. The analytic grid has positive derivative and the weight in \eqref{cauchy} is analytic and positive. Thus \cite[Theorem 1.1]{C} applies for every fixed $\delta>0$.

\begin{remark}
The simpler concavity test of \cite[Theorem 1.3]{C} has a finite range. Put $A=z(1)^2$, $B=z(2)^2$, $\mathfrak d_\delta=(B-A)/(1-B)$ and $u=(z^2-A)/((1-z^2)\mathfrak d_\delta)$. Substituting the squared integration variable in the principal value derivative of $V_0=2G\gamma_0$ gives
\[
 V_0'=\frac4{\delta(1-z^2)}\log\frac{1-u}u,\qquad
 V_0''=\frac{8z\{u(1-u)\log((1-u)/u)-u-1/\mathfrak d_\delta\}}{\delta(1-z^2)^2u(1-u)}.
\]
The maximum of $u(1-u)\log((1-u)/u)-u$ is $u_* /(1-2u_*)$ where $(1-2u_*)\log((1-u_*)/u_*)=2$ on $(0,1/2)$. The derivative decreases strictly there and the function is negative on the other half. Since $\mathfrak d_\delta=2c^2/(1+c)-1$ increases, strict concavity holds through $\delta_* \simeq 2.53891015$ defined by $\mathfrak d_{\delta_*}=1/u_*-2$, including equality where only one second derivative vanishes. Regularity persists beyond this test.
\end{remark}

\paragraph{Effect of the first observation.}
Even identical tails of the sampling measures do not determine the absolute prefactor. Starting at time zero and removing just that observation replaces $\mi$ by $\operatorname{diag}(r_i)\mi\operatorname{diag}(r_i)$. By \cite[Theorem 1.1]{C} the ratio of the new to the original $k$th eigenvalue tends to $\exp(-2\delta\widehat\omega_{q,\delta}(x))<1$, where $\widehat\omega_{q,\delta}$ is the equilibrium probability on the infinite-horizon band in $z$ and $x=2\operatorname{arctanh}(z)/\delta$.

\section{Numerical checks and limits of the estimates}
We first test the absolute normalization by extrapolation. A separate test computes the equilibrium data independently of the spectra. We also compare the two ratios in the critical window.

\paragraph{The prefactor.}
Take $\alpha=q=1/2$, odd $n$ and $k=(n+1)/2$. When $N=\nu n$ is an integer, both shifts in \eqref{sharp} vanish. For each row we fit $\log\lambda_k=a-nS+c_1/n+c_2/n^2$ at the four sizes shown. The fitted intercept estimates $\log(2\pi)$. The rows marked $\infty$ test \cite[Theorem 1.1]{C} using Section~\ref{reg}. The fits use \texttt{anc/check-sharp.py}, with $4n+90$ digits for the eigensolver. The four coefficients interpolate four values, so the discrepancies are diagnostics without error bounds.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$\delta$ & $\nu$ & Sizes $n$ & Fitted $S$ & $a-\log(2\pi)$\\
\midrule
$0.5$ & $3/5$ & 55, 65, 75, 85 & 3.001864 & $-3.37\cdot10^{-5}$\\
$0.5$ & $6/5$ & 55, 65, 75, 85 & 2.623919 & $+5.14\cdot10^{-4}$\\
$0.5$ & $\infty$ & 55, 65, 75, 85 & 2.600355 & $+8.05\cdot10^{-7}$\\
$1$ & $3/5$ & 55, 65, 75, 85 & 2.935156 & $-3.14\cdot10^{-4}$\\
$1$ & $2/3$ & 45, 57, 69, 81 & 2.886619 & $-1.10\cdot10^{-3}$\\
$1$ & $\infty$ & 55, 65, 75, 85 & 2.847007 & $+8.06\cdot10^{-7}$\\
$2$ & $5/9$ & 63, 81, 99, 117 & 3.645553 & $-3.19\cdot10^{-2}$\\
$3$ & $\infty$ & 31, 41, 51, 61 & 4.639186 & $+2.89\cdot10^{-6}$\\
$4.5$ & $\infty$ & 31, 41, 51, 61 & 6.288555 & $+2.64\cdot10^{-6}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{One extra observation.}
For $\delta=q=\alpha=1/2$, $\nu=3/5$, odd multiples $n$ of five and $k=(n+1)/2$, Theorem~\ref{main} gives two separate tests at $N=3n/5$:
\[
 \log\lambda_k(M_N)+nS\longrightarrow\log(2\pi),\qquad
 \log\frac{\lambda_k(M_{N+1})}{\lambda_k(M_N)}
 \longrightarrow 2\widehat\omega_I(l_U).
\]
Here $l_U$ is composed with $\zeta_U^{-1}$. We compute both limits independently of the spectra. The finite Hilbert inversion in Section~\ref{reg} determines the holes. We solve for the two squared endpoints, $U,\Lambda$ and $\int\hh_1$ using the mass, radius and two moment identities together with the vanishing arcsine average of $F$ on the squared band. The last condition follows by pairing the finite Hilbert transform with its arcsine null function, justified by the soft edges. The probability $\widehat\omega_I$ in squared coordinates is the normalized arcsine measure weighted by $1/\sqrt\rh$. Indeed, differentiation of its potential in y cancels this weight and leaves the principal value transform of the arcsine law, zero in the band. Continuity at both edges and positivity of the energy identify the equilibrium probability.

The calculation gives $U\simeq1.85650830$, $S\simeq3.00186421$ and $2\widehat\omega_I(l_U)\simeq1.65318346$. The predicted ratio is $5.22358$. At $n=35,65,105$ the Hankel eigenvalues give ratios $4.63063,4.88514,5.00832$, respectively. The corresponding errors in the first test are $-0.01442,-0.00774,-0.00479$. The second test still has a relative discrepancy of about $4.1\%$ at the largest size. See \texttt{anc/shift.py} and \texttt{anc/equilibrium.py}.

\paragraph{Critical window.}
For uniform rates, $\alpha=0$ and $k=n/2$, round $t_k^{(\delta)}/\delta$ to the nearest integer. The two log columns give the logarithms of the observed eigenvalue ratio and the predicted distribution ratio in \eqref{tw}. The last column gives the absolute value of the observed ratio divided by the prediction minus one, computed before rounding. Two sizes alone cannot establish the asymptotic order.
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$n$&$\delta$&$N$&$s_k$&Observed log&Predicted log&Relative error\\
\midrule
16&0.25&46&$-0.06030$&$-0.026225$&$-0.030097$&$0.388\%$\\
16&0.50&24&$0.00240$&$-0.022568$&$-0.026683$&$0.412\%$\\
16&1.00&13&$-0.24071$&$-0.037253$&$-0.045723$&$0.851\%$\\
32&0.25&93&$0.00215$&$-0.021661$&$-0.023701$&$0.204\%$\\
32&0.50&48&$-0.00670$&$-0.022146$&$-0.024503$&$0.236\%$\\
32&1.00&27&$0.01753$&$-0.020958$&$-0.024458$&$0.351\%$\\
\bottomrule
\end{tabular}
\end{center}
The script \texttt{anc/check33.py} computes spectra at 200 decimal digits of working precision. It approximates the Airy determinant on $[0,18]$ by 96 and 128 point Gauss--Legendre rules in double precision. The predicted logarithms agree between rules within $10^{-11}$. In \texttt{anc/insertion33.py}, $N=n$, $\delta=1/2$, $P$ consists of even indices and $i=n/2+1$. The log error in \eqref{I} goes from $-0.06008$ at $n=20$ to $-0.01651$ at $n=80$. These are diagnostics only.

\paragraph{Resolution.}
For $\delta=2$, $q=1/2$ and $\nu=5/9$ the exact rank margin is $N-k=n/18-1/2$, only six at $n=117$. The fitted difference is still $-0.0319$. At $\delta=3$ we estimate $\nu_c(1/2)\simeq0.52286$. At this step even $n=1000$ would leave fewer than 23 observations between $nq$ and the estimated threshold. For steps above $\delta_*$ our prefactor fits cover only the infinite horizon. For $\delta=6$, $q=0.3$ and $U=0$, the independent inversion in \texttt{anc/layer.py} estimates the width of the right saturated layer in $x$ as $4.38\cdot10^{-4}$ and the endpoint deficit $L_0-\Phi(\rh_2)$ as $8.75\cdot10^{-4}$.

For large steps the grid endpoint approaches one exponentially fast. A narrow saturated layer of width $\Delta x$ requires $n\Delta x\gg1$ for resolution in the original coordinate. The estimates are for fixed $\delta$ and give no uniform remainder as $\delta$ grows. To avoid cancellation the algebra checks in \texttt{anc/check-ri.py} use
\[
 1-z=\frac2{e^{\delta x}+1},\qquad
 a_+-y^2=(1-z)(c_++y)\left(1+\frac{1+z}{\sqrt{1+U}+\rr_U(z)}\right).
\]
The checks use synthetic admissible densities. They do not compute the equilibrium measure.

\paragraph{Disclosure.} OpenAI ChatGPT and Anthropic Claude assisted with mathematical exploration, proof development, numerical checks and review. ChatGPT also assisted with code and manuscript preparation. The proofs have not been formally verified.

\end{document}